\documentclass[a4paper,11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=23mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[unicode,hidelinks]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\GCD}{\operatorname{gcd}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\Title}{The Minimum Number of Free Integer Parameters for the Four-Cube Equation}
\newcommand{\Edition}{Preprint v1.1 \(\cdot\) 7 December 2026}
\newcommand{\EditionMetadata}{Preprint v1.1, 7 December 2026}
\hypersetup{pdftitle={\Title},pdfauthor={Wang Mite},
 pdfsubject={\EditionMetadata},
 pdflang={en}}
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\LARGE\bfseries \Title\par}
\vspace{.65em}
Wang Mite\par
\vspace{.25em}\Edition\par
\end{center}

\begin{abstract}
We show that eleven unrestricted integer parameters are necessary and sufficient for a finite collection of polynomial maps to cover the integer solutions of \(x^3+y^3+z^3+w^3=0\). The parameter count is the maximum number used by any one map. If coverage is required only for primitive solutions, with nonprimitive outputs permitted, the minimum is ten. The lower bounds hold also for rational-coefficient polynomials that take integer values at every integer input. To prove the lower bounds, we recover auxiliary polynomial gcd data from primitive solutions, force a polynomial inverse on one branch, and compare independent classes in a cotangent space. An explicit obstruction explains what is lost when the global multiplier in the companion parametrization is fixed to one.
\end{abstract}


\section{Statement and the role of the multiplier}

Let \(S\) be the ordered integer solution set of the four-cube equation. A map in a cover is a tuple \(f\in\Z[t_1,\ldots,t_n]^4\) taking \(\Z^n\) into \(S\) at every input. A solution is primitive when the gcd of its four coordinates is \(1\). Vaserstein's Example~11 asks for the existence of a finite polynomial cover \cite{vaserstein}. We measure the size of such a cover by the maximum number of freely chosen integer inputs of one map.

\medskip
\noindent\textbf{Theorem.}\enspace
A finite polynomial cover of \(S\) has a map with at least eleven parameters. A finite cover of all primitive points of \(S\), allowing nonprimitive outputs in \(S\), has a map with at least ten parameters. Both bounds are attained. The lower bounds remain valid if coverage is taken up to coordinate permutation.

\medskip
The companion preprint \cite{companion} gives one eleven-parameter formula \(kG\) and uses the three cyclic orders of its last three outputs for ordered coverage. In its recovery proof \(|k|\) is the content of the target. For a primitive target, a sign \(k=-1\) can be absorbed into \(G\) by reversing the signs of \(u,v,n,t\) together, since \(F\) below is cubic and \(R\) is linear in those variables. Thus \(G\) and its indicated cyclic orders cover every primitive point and both upper bounds are attained. The lower bounds allow arbitrary degrees and any finite number of maps. Coordinate permutations may be absorbed by adding finitely many maps. For integer-valued rational polynomials, take a common denominator \(M\) and substitute \(t_i=M u_i+r_i\) on each residue class. The constant term is integer by hypothesis and every nonconstant coefficient is integer by expansion, so the substitution reduces to the integer-coefficient case.

\subsection*{A multiple missed at \(k=1\)}

We use the cubic vector that also appears in the proof of the lower bound. For \(T=(a,b,c)\), put
\begin{align}
 P(T)&=a^2+ab+b^2, & Q(T)&=P(T)-3c(a+b-c), \notag\\
 F(T)&=Q(T)(a,c,-b,-c)+P(T)(c,c-a,-c,b-c). \label{eq:F}
\end{align}
The ten-parameter part \(G\) of the companion formula satisfies \(D G=F(R)\), where
\begin{align*}
 d_j&=r_j^2+r_js_j+s_j^2,\qquad D=d_1d_2d_3,\qquad
 R=D(u,v,n)+t\sum_{j=1}^3 (D/d_j)V_j,\\
 V_1&=(r_1,s_1,0),\qquad V_2=(r_2,s_2,r_2+s_2),\qquad V_3=(r_3,r_3,-s_3).
\end{align*}
Here \(D/d_j\) denotes the product of the other two norms. With \(t=0\) and all direction pairs \((1,0)\), \(G=F(u,v,n)\). In particular \(X=F(1,-1,-1)=(3,-6,5,4)\), and \(F(2,-2,-2)=8X\). Even though \(G\) does produce some multiples, it misses \(5X=(15,-30,25,20)\) in every order.

In fact, if all four \(G_i\) are divisible by \(5\), their sum is divisible by \(25\). If some \(d_j=0\), its parameter pair is zero. Each component of \(R\) vanishes to order at least one in this pair, and \(D\) has degree two in it. Comparing orders in \(D G=F(R)\) gives \(G=0\) at that pair. Otherwise write \(a_j=\min(\ord_5(r_j),\ord_5(s_j))\), \(A=\sum a_j\), \(m=\max a_j\), with the valuation of zero taken to be \(+\infty\). The norm form is anisotropic modulo \(5\), so \(\ord_5(D)=2A\). If \(A=0\) and \(5\) divides all of \(F(R)\), then \(R=0\bmod 5\). Indeed, for \(T=(a,b,c)\), the two pair sums \(F_1+F_3=(a-b)Q\) and \(F_2+F_4=-(a-b)P\) first force \(a=b\bmod 5\). For \(a=b\), the formula reduces to \(3(a^2-ac+c^2)(a,c-a,-a,a-c)\), which can vanish modulo \(5\) only at the origin. Thus in this case \(125\) divides all four outputs.

When \(A>0\), \(5^{2A-m}\) divides \(R\) coordinatewise, and \(5^{4A-3m}\) divides \(G\) coordinatewise. The exponent is at least two except when \(A=m=1\). In that case \(R/5\bmod 5\) is in the span of \(V_j/5\) for the unique \(a_j=1\). Consequently one of \(c,\ a+b-c,\ a-b\) vanishes at \(R/5\bmod 5\). The identity \(\sum F_i=-3(a-b)c(a+b-c)\), applied to \(G/5=F(R/5)/(D/25)\), proves the assertion in the remaining case. The sum of the coordinates of \(5X\) is \(30\). Taking \(k=5\) restores this solution. This obstruction concerns the companion formula. The following sections prove a lower bound for all finite polynomial covers.

\section{A test family and its gcd data}
\label{sec:test}

Put \(E=\Z[\omega]\) and \(K=\Q(\omega)\), where \(\omega^2+\omega+1=0\). A bar denotes conjugation. In \eqref{eq:F}, write \(A_0=(a,c,-b,-c)\), \(B_0=(c,c-a,-c,b-c)\). Direct expansion gives \(\sum_i(sA_{0,i}+tB_{0,i})^3=(a-b)(s^2+st+t^2)(Ps-Qt)\). Hence \(F\) solves the cubic identity. Its six base points used here are
\[
 b_1=(\omega,1,0),\qquad b_3=(\omega,1,1+\omega),\qquad
 b_5=(-\omega,-\omega,1),\qquad b_{2j}=\bar b_{2j-1}.
\]
They satisfy \(F(b_i)=0\), and every three are linearly independent. For each odd \(i\), take two independent ordinary coefficients for each of \(e_i,y_i\) in the basis \(1,\omega\), and take the adjacent even index by conjugation. With an independent triple \(Z\), these give a fifteen-dimensional affine space \(B\) over \(\Q\). Over \(K\), the twelve \(e_i,y_i\) and the three components of \(Z\) are independent. Set
\[
 L=\prod_{i=1}^6 e_i,\qquad U=Z+\sum_{i=1}^6 b_i y_i/e_i,\qquad
 V=LU,\qquad H=F(V)/L=L^2F(U).
\]
Modulo \(e_i\), \(V\) is proportional to \(b_i\). Thus each \(e_i\) divides \(F(V)\), and these factors are pairwise coprime over \(K\). In ordinary coordinates \(V\) and \(L\) are integral polynomials, and \(L\) is a primitive polynomial, a product of three monic norm forms. Conjugation and Gauss's lemma give \(H\in\Z[B]^4\). At the input \(s_0\) defined by \(e_i=1,\ y_i=0,\ Z=(1,-1,-1)\), the value \(H(s_0)=X\) is primitive.

Let \(\ell_{ij}(T)=\det(b_i,b_j,T)\). The following polynomial functions will suffice: the six \(E_i=e_i\) and the five \(L_{ij}\) listed in the table, where
\[
 L_{ij}=\left(\prod_{\nu\ne i,j}e_\nu\right)\ell_{ij}(U).
\]
The latter are polynomials since \(\ell_{ij}(b_i)=\ell_{ij}(b_j)=0\). Such exceptional and joining-line coordinates also occur in Cox rings of cubic surfaces \cite[\S2]{cox}. Here the table identifies them as polynomial gcds of pairs of the form \(H_i+\eta H_j,\ H_k+\theta H_l\), up to a constant in \(K^\times\). The symbols \(0,1,2\) for \(\eta,\theta\) mean \(1,\omega,\bar\omega\). The last columns record a finite verification of the table.
\begin{center}
\begin{tabular}{cccccc}
\toprule
\((ij)(kl)\)& \(\eta\theta\)& \(\GCD\)& Line \(b_i b_j\)&
Degree on pencil&Common double point\\
\midrule
\(12\,34\)&00&\(L_{12}\)&\(12\)&1&--\\
\(12\,34\)&12&\(E_4\)&--&0&\(b_4\)\\
\(12\,34\)&21&\(E_3\)&--&0&\(b_3\)\\
\(13\,24\)&00&\(L_{56}\)&\(56\)&1&--\\
\(13\,24\)&10&\(L_{13}\)&\(13\)&1&--\\
\(13\,24\)&11&\(E_1\)&--&0&\(b_1\)\\
\(13\,24\)&20&\(L_{24}\)&\(24\)&1&--\\
\(13\,24\)&22&\(E_2\)&--&0&\(b_2\)\\
\(14\,23\)&00&\(L_{34}\)&\(34\)&1&--\\
\(14\,23\)&12&\(E_6\)&--&0&\(b_6\)\\
\(14\,23\)&21&\(E_5\)&--&0&\(b_5\)\\
\bottomrule
\end{tabular}
\end{center}

To verify a row, let \(A=F_i+\eta F_j\), \(C=F_k+\theta F_l\). For the pencil column substitute \(T=(2,-3,5)+u(7,11,-13)\) in both cubics and take their one-variable gcd in \(K[u]\). Both have nonzero cubic coefficient, so every homogeneous common factor retains its degree on this pencil. In a line row, substitution \(T=u b_i+v b_j\) for the indicated line gives two zero polynomials, certifying the linear factor. For the last column compute \(\min(\ord_{b_\nu} A,\ord_{b_\nu} C)\) by expanding \(A(b_\nu+u W), C(b_\nu+u W)\) in \(u\) for a variable triple \(W\). The minimum is two at the indicated double point and one at every other base point. In the line rows it is one at all six points. These checks use \(\omega^2=-1-\omega\). For example, the first row uses \(F_1+F_2=3c(b^2-bc+c^2)\) and \(F_3+F_4=-3c(a^2-ac+c^2)\).

After inverting the \(e_\nu\), the change from \(Z\) to \(U\) is an automorphism, so the computation in \(K[T]\) gives the gcd away from these factors. The \(e_\nu\)-valuation of \(A(V)/L\) is \(\ord_{b_\nu}A-1\). To see equality, write \(V=(L/e_\nu)y_\nu b_\nu+e_\nu W'\). At \(e_\nu=0\) the first scalar is generically nonzero, and the independent \(Z\) gives arbitrary \(W'\). Homogeneity shows that the first nonzero coefficient in the expansion at \(b_\nu\) survives. The same argument applies to \(C\). In a line row \(\ell_{ij}(U)\) has simple poles at precisely the other four \(e_\nu=0\) and is generically nonzero at \(e_i=e_j=0\) considered separately. Its polynomial representative with zero \(e_\nu\)-valuations is \(L_{ij}\). This proves the table in \(K[B]\). The two distinct gcds \(E_3,E_4\) imply that the four \(H_i\) have no common polynomial factor.

\section{The gcd data require eleven independent classes}
\label{sec:cotangent}

Split the eleven functions in the table into their coefficients in \(1,\omega\). Denote the resulting rational polynomial map by \(b:B\to Y\), with \(Y\) its Zariski-closed image closure. The \(E_i\) recover \(e_1,\ldots,e_6\). Dividing \(L_{12},L_{34},L_{56}\) by the corresponding products of \(e_\nu\) gives nonzero multiples of the values of \(c,a+b-c,a-b\) at \(U\). These form a basis of linear forms. Writing \(\mathbf e,\mathbf y\) for the respective six ordinary coefficients, we obtain
\[
 \Q(Y)=\Q(\mathbf e,U),\qquad \dim Y=9,\qquad
 \Q(B)=\Q(Y)(\mathbf y).
\]
Indeed, the recovery of \(U\) over \(K\) descends to \(\Q\) by conjugation, and \(Z=U-\sum b_i y_i/e_i\). The six entries of \(\mathbf y\) are independent over \(\Q(\mathbf e,U)\), since \(Z\mapsto U\) is a translation after inverting the \(e_i\). Thus the last extension is purely transcendental. In \(K[B]\), consider the intersection ring and its ideal of functions vanishing at the origin
\[
 \mathcal R=K[B]\cap K(e_1,\ldots,e_6,U),\qquad
 \mathfrak m=\{g\in\mathcal R:g(0)=0\}.
\]

Give \(e_i,y_i\) weight one in the \(i\)-th grading and zero in the other five. Give \(Z\) zero weight there. In a seventh grading, give \(y_i,Z_j\) degree one and \(e_i\) degree zero. Inverting the \(e_i\) identifies \(K[B][e_1^{-1},\ldots,e_6^{-1}]\) with \(K[e^{\pm1},y,U]\). Its intersection with \(K(e,U)\) is \(K[e^{\pm1},U]\), since the \(y_i\) are independent there. Both rings in the intersection are graded by these seven degrees inside the localization. Each multihomogeneous component of \(\mathcal R\) therefore has the form \(e^{\mathbf m}h(U)\), with \(h\) homogeneous. The original polynomial ring has only nonnegative degrees, so all \(m_i\ge0\). For a linear \(h\), this expression is polynomial exactly when \(h(b_i)=0\) for every \(i\) with \(m_i=0\), by the definition of \(U\).

Each \(E_i\) has total degree one. A line function \(L_{ij}\) has \(U\)-degree one and weights zero at \(i,j\), one elsewhere. A product of two positive-degree homogeneous elements in this multidegree would have one factor of \(U\)-degree zero divisible by some \(e_k\), \(k\ne i,j\). The other factor would have a linear form vanishing at \(b_i,b_j,b_k\), which is impossible for a nonzero form. Thus the component of \(\mathfrak m^2\) in each listed multidegree is zero. All eleven degrees are distinct, so their classes in \(\mathfrak m/\mathfrak m^2\) are linearly independent. If all eleven functions are polynomials in \(\phi_1,\ldots,\phi_n\in\mathcal R\), expansion at \((\phi_1(0),\ldots,\phi_n(0))\) puts their classes in the span of the \(n\) classes of \(\phi_j-\phi_j(0)\). Hence \(n\ge11\).

Explicitly, if \(z=P(\phi_1,\ldots,\phi_n)\) and \(z(0)=0\), put \(q_j=\phi_j(0)\). Modulo \(\mathfrak m^2\) the Taylor expansion reads
\[
 [z]=\sum_{j=1}^n \frac{\partial P}{\partial t_j}(q_1,\ldots,q_n)[\phi_j-q_j].
\]
The ambient ring in this calculation is \(\mathcal R\). The inverse coordinates obtained below must therefore be both polynomials on \(B\) and rational functions of the gcd data.

\section{Forcing a polynomial inverse branch}
\label{sec:inverse}

\noindent\textbf{Inverse-branch lemma.}\enspace
Let \(a_j:X_j\to Y\) be finitely many polynomial maps over \(\Q\), with \(X_j\subset\A^{n_j}\) closed and \(\dim X_j\le9\). Fix \(M_0\ge1\) and a nonempty open subset \(B^\circ\subset B\). Suppose that for each integer \(s\in B^\circ\) with \(s\equiv s_0\bmod M_0\) and \(H(s)\) primitive, some \(a_j\) takes an integer point to \(b(s)\). Then some irreducible component of an \(X_j\) is birational to \(Y\) via \(a_j\), and its rational inverse \(\psi\) has polynomial pullback \(\phi=\psi\circ b\) on \(B\). In particular \(a_j(\phi)=b\) as a polynomial identity, and every coordinate of \(\phi\) belongs to \(\Q[B]\cap\Q(Y)\), with the latter field embedded by \(b^*\).

\medskip
\noindent\textbf{Dominant components.}\enspace
Work with the reduced sources and decompose them over \(\Q\). Remove from \(Y\) the closures of the images of nondominant components. For a \(\Q\)-irreducible component that is not geometrically integral, every rational point belongs to the intersection of its distinct geometric components, since those components are conjugate. The closure of the image of this locus has dimension at most eight and can also be removed. Every remaining dominant component \(X\) has dimension nine, since \(\dim Y=9\). Hence \(\Q(X)/\Q(Y)\) is a finite extension of some degree \(d\). All the deletions pull back to proper closed subsets of \(B\), since \(b\) is dominant.

If \(d>1\), base change along \(b\) preserves the generic degree and integrality: writing \(\mathbf y\) for the six independent coefficients of Section~\ref{sec:cotangent}, the generic algebra is the field \(\Q(X)(\mathbf y)\) over \(\Q(B)=\Q(Y)(\mathbf y)\), still of degree \(d\). By shrinking the target, we may restrict to a finite morphism from an open of \(X\): choose an affine open on which the map is generically finite and then finite over a target open, and remove the image closure of its complement, of dimension at most eight. Thus the \(s\) obtained from rational points on this component belong, outside a proper closed subset, to a thin subset of \(B(\Q)\) of type II. Finitely many such thin sets and proper closed subsets have only \(o(N^{15})\) integer points in boxes of side \(O(N)\), by quantitative Hilbert irreducibility \cite{cohen,serre}. If \(d=1\), the map is birational. Restrict to isomorphic dense opens in \(X\) and \(Y\) and delete the image closure of the complement in \(X\). Any preimage on \(X\) above the remaining open is then the unique rational inverse \(\psi\).

\medskip
\noindent\textbf{Congruences excluding poles.}\enspace
Suppose every degree-one inverse has a pulled-back coordinate \mbox{\(A/C\notin\Q[B]\)}. Choose \(A,C\in\Z[B]\) coprime over \(\Q\), with \(C\) nonconstant, by clearing a common coefficient denominator. Let \(D\) be an irreducible factor of \(C\) over \(\overline{\Q}\). It divides neither \(A\) nor all four \(H_i\): otherwise the product of the distinct normalized conjugates of a common factor would descend to a common factor over \(\Q\). Thus some \(H_i\) and \(A\) are both nonzero at an algebraic point \(P\) on \(D=0\). Choose a prime \(q\nmid M_0\) splitting completely in a Galois number field containing \(P\), distinct from the primes already used. Chebotarev's theorem supplies infinitely many choices \cite[Corollary~8.32]{milne}. Avoid the finitely many primes at which the coordinates of \(P\) are nonintegral or either nonzero value \(A(P),H_i(P)\) reduces to zero. Reduction at a prime above \(q\) gives \(r_q\in B(\mathbb F_q)\) with
\[
 C(r_q)=0,\qquad A(r_q)\ne0,\qquad H_i(r_q)\ne0 .
\]
For any integer \(s\equiv r_q\bmod q\) where the inverse coordinate is defined, its \(q\)-valuation is negative. If necessary, include \(C\ne0\) in the fixed open on \(B\). This congruence rules out that branch while allowing \(H(s)\) to be primitive at \(q\).

\medskip
\noindent\textbf{Primitive points survive all exclusions.}\enspace
Use the Chinese remainder theorem to combine the original condition modulo \(M_0\) and the congruence for each pole into \(s=r+M u\), with \(M=M_0\prod q\). The four polynomials \(H_i(r+M u)\) have no common nonconstant factor, since the change of variables is invertible over \(\Q\). At a prime dividing \(M_0\), \(H(r)\equiv H(s_0)\) and \(H(s_0)\) is primitive. At every new prime dividing \(M\), the condition \(H_i(r_q)\ne0\) holds for at least one \(i\). At a prime not dividing \(M\), take \(u\equiv M^{-1}(s_0-r)\) modulo that prime. Hence there is no prime dividing all four values for every integer \(u\). The Ekedahl--Poonen formula gives positive density for primitive values in positive integer boxes in \(u\) \cite[Theorem~1.5]{bodin}. Their images \(s=r+M u\) number \(\gg N^{15}\) for \(u\) in boxes of side \(N\) and lie in a box of side \(O(N)\) in \(s\). Deleting the \(o(N^{15})\) points from the thin and closed sets still leaves a primitive test input. This input has no integral preimage under any proposed branch, a contradiction.

Some degree-one inverse therefore has all its pullback coordinates in \(\Q[B]\). Each is also a rational function of \(b(s)\), because the original inverse is defined on \(Y\). The equality \(a_j(\phi)=b\) on a dense open extends to all of \(B\) as a polynomial identity.

\section{Arithmetic restrictions on an arbitrary cover}

\subsection{Specialization of pairwise gcds}
\label{sec:pair}

Let \(v\in\Z[\mathbf t]^4\) solve the cubic identity. For a complementary pairing choose \(A=v_i+\eta v_j\), \(C=v_k+\theta v_l\), and write \(A=g a,\ C=g c\) with \(g\) their polynomial gcd in \(E[\mathbf t]\). The two remaining linear factors in the respective pairs are \(A',A''\) and \(C',C''\). Since \(a,c\) are coprime, \(c\mid A'A''\) and \(a\mid C'C''\) follow from \(a A'A''=-c C'C''\). If \(v(\mathbf t)\) is primitive, the gcd of the values of \(a,c\) is a unit times \((1-\omega)^h\) with \(0\le h\le2\). Indeed, at a common prime outside \(3\), the divisibilities would give two distinct zero linear factors in each pair, forcing all four ordinary coordinates to be divisible by the prime below it. At the prime \(\lambda=1-\omega\), if both reduced values were divisible by \(\lambda^3\), take a pair with a coordinate that is a unit at \(\lambda\). Its second coordinate is also a unit because its selected linear factor vanishes modulo \(\lambda\). The two other linear factors of that pair differ from the selected one by \(\lambda\) times a unit, so each has valuation one. Their product cannot be divisible by \(\lambda^3\). If one selected polynomial vanishes identically, use the other as gcd. Pairs whose two evaluated values vanish can be omitted from the test open set.

Apply this result to \(H(s)\) and any map \(v(\mathbf t)=\pm H(s)\), at primitive specializations. For each of the eleven table entries, the polynomial gcd in \(H\), evaluated at \(s\), is the corresponding polynomial gcd in \(v\), evaluated at \(\mathbf t\), multiplied by a constant from a finite set. This set accounts for the six units, the possible powers of \(\lambda\) and their reciprocals, and the choice of polynomial normalization. Split both sides into the ordinary coefficients in \(1,\omega\). Each choice of the eleven constants thus gives a polynomial map in \(\mathbf t\) whose value is \(b(s)\) at the relevant hits. A map in which both selected polynomials are identically zero in a row cannot hit the test points retained for that row.

The comparison uses the gcd of the two \emph{evaluated} linear factors, which is unchanged up to a unit when the whole quadruple changes sign. For each fixed polynomial map and each row, the two polynomial gcd values differ from this numerical gcd by factors from finite sets. The quotient of these factors, including the fixed scalar between a table entry and its chosen gcd, gives the constants used in the maps \(a_j\).

\subsection{An inert prime forces the overall factor}
\label{sec:inert}

\noindent\textbf{Content lemma.}\enspace
For a finite collection of nonzero polynomial maps \(f\in\Z[\mathbf t]^4\) satisfying the cubic identity, write \(f=D_f v\), where \(D_f\) is a gcd in \(\Z[\mathbf t]\). In particular, \(v_i\) have no common nonconstant factor over \(\Q\). There is a prime \(p>19\), \(p\equiv2\bmod3\), depending only on this collection, with the following property. Let \(X'=(x,y,z,w)\) be primitive and assume that
\[
 p\nmid (x+y)(x+z)(x+w)(x+y+z+w).
\]
If \(f(\mathbf t)=pX'\) at an integer input, then \(D_f(\mathbf t)=\varepsilon p\) and \(v(\mathbf t)=\varepsilon X'\) for \(\varepsilon=\pm1\). Moreover, \(D_f\) is nonconstant.

\medskip
\noindent\textbf{The three gcds of pair sums.}\enspace
Write \(s_v=\sum v_i\). Maps with \(s_v=0\) identically cannot hit the chosen targets, so assume \(s_v\ne0\). A pair sum cannot vanish identically: the cubic identity would then force its complementary pair sum to vanish as well. Let \(g_j=\GCD_{\Q[\mathbf t]}(v_1+v_j,s_v)\) for \(j=2,3,4\). We claim that
\begin{equation}
  g_2g_3g_4=c_0s_v,\qquad c_0\in\Q^\times . \label{eq:gcd-product}
\end{equation}
Fix an irreducible factor \(\Pi\mid s_v\) and put \(m=\ord_\Pi s_v\). Some coordinate \(v_i\) is not divisible by \(\Pi\). Denote the other coordinates by \(l,m',n\). The cubic identity and the identity \((l+m'+n)^3-l^3-m'^3-n^3=3(l+m')(l+n)(m'+n)\) yield
\[
  3(l+m')(l+n)(m'+n)=s_v(s_v^2-3s_v v_i+3v_i^2).
\]
The factor in parentheses is nonzero modulo \(\Pi\), so the three left-hand valuations add to \(m\) and each is at most \(m\). These three pairs meet the three complementary pairings once each. For any pair sum \(A\) its complementary sum is \(s_v-A\), and
\[
  \min(\ord_\Pi A,m)=\min(\ord_\Pi(s_v-A),m).
\]
Consequently the three truncated valuations are exactly those of the \(g_j\) and sum to \(m\). Irreducible factors outside \(s_v\) occur in none of the \(g_j\). This gives \eqref{eq:gcd-product}.

\medskip
\noindent\textbf{Norm parity at an inert prime.}\enspace
For \(j=2,3,4\), let \(k,l\) be the complementary indices. Set \(a'_j=(v_1+v_j)/g_j\) and \(c'_j=-(v_k+v_l)/g_j\). Any common factor before division divides \(s_v\), so \(a'_j,c'_j\) are coprime. Factoring the two sums of cubes gives
\begin{equation}
 \frac{a'_j}{c'_j}=\Norm_{K/\Q}
 \left(\frac{v_k+\omega v_l}{v_1+\omega v_j}\right). \label{eq:quotient-norm}
\end{equation}
Coprimality persists over \(K\) by taking the product of the conjugates of any common factor. Normalize irreducibles of \(K[\mathbf t]\) to leading coefficient one with respect to a fixed monomial order. For an irreducible fixed by conjugation, the valuation of a rational-function norm is twice the original valuation. For a pair exchanged by conjugation, the two valuations of the norm are equal. By coprimality in \eqref{eq:quotient-norm}, the positive valuations are precisely the exponents in \(a'_j\). Form \(R_j\in K[\mathbf t]\) by taking half the exponent at each fixed irreducible and the full exponent at one of each conjugate pair. The normalized factors of \(R_j\bar R_j\) give all the factors of \(a'_j\), so \(a'_j=c_j R_j\bar R_j\) with \(c_j\in\Q^\times\).

Choose \(p>19\) with \(p\equiv2\bmod3\), avoiding the finite set of primes dividing a numerator or denominator of any of the \(c_0,c_j\), a coefficient denominator of the \(g_j\) or \(R_j\) in \(1,\omega\) coordinates, or a nonzero constant \(D_f\). Such a prime exists because there are infinitely many primes congruent to \(2\) modulo \(3\). In this case \(p\) is inert in \(K\) and is a uniformizer at its unique prime above \(p\). For \(R_j(\mathbf t)\ne0\), its valuation there equals that of its conjugate. Thus \(\ord_p a'_j(\mathbf t)\) is even. All \(g_j(\mathbf t)\) are \(p\)-integral at integer inputs.

\medskip
\noindent\textbf{Application to a hit.}\enspace
If \(f(\mathbf t)=pX'\), then \(D_f(\mathbf t)\) divides the content \(p\), so its only possibilities are \(\pm1,\pm p\). If \(D_f(\mathbf t)=\pm1\), then \(v(\mathbf t)=\pm pX'\), so all three selected pair sums and \(s_v(\mathbf t)\) are nonzero of valuation one. Since \(v_1+v_j=g_j a'_j\), each \(g_j(\mathbf t)\) has nonnegative valuation and each \(a'_j(\mathbf t)\) has even nonnegative valuation. The latter nonnegativity also follows from \(a'_j=c_j R_j\bar R_j\) and the choice of \(p\). The only possible split of one is therefore \(\ord_p g_j(\mathbf t)=1\). Equation \eqref{eq:gcd-product} would have valuation three on the left and one on the right, a contradiction. The remaining values are \(\pm p\), and our exclusion of primes dividing constant \(D_f\) ensures that an admissible hit comes from a nonconstant \(D_f\).

\section{Putting the restrictions together}

Suppose a finite cover of all integer solutions uses at most ten parameters in every map. Choose \(p\) as in Section~\ref{sec:inert} and restrict the test inputs to \(s\equiv s_0\bmod p\) with \(H(s)\) primitive. The four sums in the inert-prime condition at \(s_0\) are \(-3,8,7,6\), so the condition holds on this class. Every \(pH(s)\) must be covered. For a hit, \(v=\pm H(s)\) and \(D_f(\mathbf t)=\pm p\). Section~\ref{sec:pair} extracts the finite list of gcd maps in the parameters. For each one retain the intersection of its inverse image of \(Y\) with \(D_f=\pm p\). This is a closed source of dimension at most nine since \(D_f\) is nonconstant. Section~\ref{sec:inverse} now gives an inverse branch \(\phi\) factoring \(b\) polynomially through at most ten coordinates. Since \(\phi\) is also rational in \(b\), its coordinates lie in \(\mathcal R\). The eleven table functions are therefore polynomials in at most ten elements of \(\mathcal R\), contradicting Section~\ref{sec:cotangent}.

If a finite cover of the primitive solutions uses at most nine parameters per map, apply Section~\ref{sec:pair} directly to its hits of \(H(s)\). The inverse images of \(Y\) already have dimension at most nine, without an inert-prime restriction. The same inverse-branch and cotangent arguments give the contradiction. This proves both lower bounds.

\section*{Acknowledgment of AI assistance}

The author used ChatGPT and Codex to explore arguments, assist with symbolic checks, and revise the exposition. The author is responsible for the mathematical claims and the final text.

\end{document}